\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact stabilizer extent of multi-controlled Z and phase gates for every number n >= 2 of qubits},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Dn}{\mathcal{D}_n}
\newcommand{\nrm}[1]{\lVert #1\rVert_{\mathcal{D}}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\Hx}{\mathsf{H}}

\title{Exact stabilizer extent of multi-controlled Z and phase gates\\ for every number $n\ge2$ of qubits}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
The stabilizer extent $\xi(U)$ of a unitary $U$ is the least squared $\ell_1$-norm of the coefficients of a decomposition of $U$ into Clifford unitaries; it governs the cost of sum-over-Cliffords classical simulation. We prove that the multi-controlled $Z$ gate on $n$ qubits has
\[
\xi(C^{n-1}Z)=\Bigl(\frac{5\cdot2^{n-2}-2}{3\cdot2^{n-2}}\Bigr)^2\qquad\text{for every }n\ge2,
\]
which increases strictly to $25/9$. The proof gives a dual vector and an optimal decomposition into the identity and the sign flips of the codimension-$2$ affine subspaces through the all-ones basis state, and every optimal decomposition into Clifford unitaries uses only these unitaries. For the multi-controlled phase gates $C^{n-1}P(\theta)$ we reduce the extent to a convex problem on seven planar points and solve it in closed form for every $n\ge2$ and $\theta$. On $[0,\pi]$ the angle of largest extent increases strictly to $3\pi/4$, not to $\pi$ as conjectured by Camillo et al. We also find the extent of the state $C^{n-1}Z\lvert+\rangle^{\otimes n}$ for every $n\ge4$.
\end{abstract}

\section{Introduction}

Sum-over-Cliffords simulation writes each non-Clifford gate $U$ of a circuit as $U=\sum_j c_jC_j$ with Clifford unitaries $C_j$; the cost of the resulting classical simulation grows with $\lVert c\rVert_1^2$ \cite[Sect.~2.3]{BBC19}. The least such value is the \emph{stabilizer extent} of $U$ \cite[Def.~6]{BBC19}:
\[
\xi(U)=\min\Bigl\{\Bigl(\sum_j|c_j|\Bigr)^2:\ U=\sum_jc_jC_j,\ c_j\in\C,\ C_j\ \text{Clifford}\Bigr\}.
\]
Multiplying optimal decompositions of the gates, a circuit with $m$ copies of $U$ and otherwise Clifford gates is a combination of Clifford circuits with $\lVert c\rVert_1^2=\xi(U)^m$, so $\xi(U)$ is the factor the cost bound pays per copy of $U$.

\paragraph{Background.} An $n$-qubit unitary acts on $\C^{2^n}$, with orthonormal basis $\lvert x\rangle$, $x\in\F_2^n$. The Pauli group is generated by $iI$, the bit flips $X_j$ and the sign flips $Z_j\colon\lvert x\rangle\mapsto(-1)^{x_j}\lvert x\rangle$, $1\le j\le n$. A unitary $C$ is a \emph{Clifford unitary} if $CPC^\dagger$ is, up to a scalar, in the Pauli group for every Pauli $P$; up to global phases the Clifford unitaries are generated by the Hadamard gates (the matrix $\frac1{\sqrt2}\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$ on one qubit), the phase gates $S_j\colon\lvert x\rangle\mapsto i^{x_j}\lvert x\rangle$ and the gates $CZ_{jl}\colon\lvert x\rangle\mapsto(-1)^{x_jx_l}\lvert x\rangle$. A \emph{stabilizer state} is a state $C\lvert0^n\rangle$ with $C$ Clifford, for example $\lvert+\rangle^{\otimes n}=2^{-n/2}\sum_x\lvert x\rangle$, a basis state $\lvert x\rangle$, or the Bell state $(\lvert00\rangle+\lvert11\rangle)/\sqrt2$; tensor products of stabilizer states are stabilizer states, and Clifford unitaries map stabilizer states to stabilizer states.

We determine $\xi$ for the multi-controlled $Z$ gate $C^{n-1}Z=\mathrm{diag}(1,\dots,1,-1)$ on $n$ qubits and for the multi-controlled phase gates $C^{n-1}P(\theta)=\mathrm{diag}(1,\dots,1,e^{i\theta})$; $S=P(\pi/2)=\mathrm{diag}(1,i)$ is the phase gate. Camillo et al.\ computed $\xi(C^{n-1}Z)$ numerically for $n\le7$ \cite[Table~I]{CPHB}; the value $16/9$ at $n=3$ is due to Bravyi et al.\ \cite[Eq.~(31)]{BBC19}. Write $k=2^{n-2}$ throughout, $1^n\in\F_2^n$ for the all-ones vector (the basis state $\lvert1^n\rangle$ is the one on which $C^{n-1}Z$ acts by $-1$), $\delta_{1^n}$ for its indicator function, and for $A\subseteq\F_2^n$ let $\Pi_A$ be the projector onto the span of the basis states $\lvert x\rangle$, $x\in A$.

\begin{theorem}\label{thm:A}
For every $n\ge2$,
\[
\xi(C^{n-1}Z)=\Bigl(\frac{5k-2}{3k}\Bigr)^2=\Bigl(\frac53-\frac{2^{3-n}}{3}\Bigr)^2 .
\]
The value increases strictly with $n$, every value is below $25/9$, and $\lim_{n\to\infty}\xi(C^{n-1}Z)=25/9$. An optimal decomposition is
\[
C^{n-1}Z=\frac{M}{N-M}\,I+\frac1{N-M}\sum_{V}\bigl(I-2\Pi_{1^n+V}\bigr),
\]
the sum over all $(n-2)$-dimensional linear subspaces $V\le\F_2^n$, where $N=(2^n-1)(2^{n-1}-1)/3$ is the number of such $V$ and $M=(2^{n-1}-1)(2^{n-2}-1)/3$ is the number of them containing a given nonzero vector. Each $I-2\Pi_{1^n+V}$ is a real diagonal Clifford unitary. The sum may also run over the $2^n-1$ terms $\sigma^jV$, $0\le j<2^n-1$, of one orbit of a Singer cycle $\sigma$ (multiplication by a primitive element of $\F_{2^n}\cong\F_2^n$), repeated subspaces counted with their multiplicity, with coefficients $\frac{k-1}{3k}$ on $I$ and $\frac1{3k}$ on each term (Remark~\ref{rem:singer}). Every optimal decomposition of $C^{n-1}Z$ into Clifford unitaries is, after the unit scalars are moved into the coefficients, a nonnegative combination of $I$ and the unitaries $I-2\Pi_{1^n+V}$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:A} is an exact value for every $n\ge2$, not an asymptotic estimate; at $n=1$ the formula gives $1/9$, while $Z$ is Clifford and $\xi(Z)=1$. The extent is the one of Bravyi et al.\ for unitaries: complex coefficients and all $n$-qubit Clifford unitaries. Theorem~\ref{thm:A} does not give the stabilizer rank or the $T$-count of $C^{n-1}Z$, nor the extent of a tensor power $(C^{n-1}Z)^{\otimes m}$, and it is not the extent of the state $C^{n-1}Z\lvert+\rangle^{\otimes n}$, which is smaller for every $n\ge5$ (Theorem~\ref{thm:D}).

\paragraph{The idea of the proof.} By a theorem of Camillo et al.\ the optimum may be taken over diagonal Clifford unitaries, whose diagonals are, up to a unit factor, the functions $i^{b\cdot x}(-1)^{q(x)}$ with $q$ quadratic over $\F_2$. By norm duality, every $w\colon\F_2^n\to\C$ with $|\sum_xw(x)\psi(x)|\le1$ for all such $\psi$ gives $\sqrt{\xi(C^{n-1}Z)}\ge\mathrm{Re}\sum_xw(x)f(x)$, where $f$ is the diagonal of $C^{n-1}Z$. The dual vector $w=(1-k\,\delta_{1^n})/(3k)$ has $\sum_xw(x)\psi(x)=\frac43(g-\frac14)$ for each such $\psi$ normalized by $\psi(1^n)=1$, where $g$ is the mean of $\psi$. A Gauss-sum computation in $\Z[i]$ confines $g$ to a hexagon that lies in the disk of radius $\frac34$ about $\frac14$ and touches its boundary only at $1$ and $-\frac12$. This gives the lower bound and names every diagonal Clifford unitary that can occur in an optimal decomposition; the decomposition above, a nonnegative multiple of the identity plus equal multiples of all those sign flips, attains it.

\paragraph{Phase gates.} The same hexagon governs every $C^{n-1}P(\theta)$. Set $\varepsilon=2^{-n}$ and $u_\theta=\varepsilon+(1-\varepsilon)e^{i\theta}$, and let
\[
T=\Bigl\{1,\ \tfrac{1+i}2,\ \tfrac{1-i}2,\ \tfrac12,\ -\tfrac12,\ \tfrac i2,\ -\tfrac i2\Bigr\}\subset\C .
\]

\begin{theorem}\label{thm:B}
For every $n\ge2$ and every real $\theta$, $\sqrt{\xi(C^{n-1}P(\theta))}$ is the least value of $\sum_{g\in T}|\mu_g|$ over complex weights with $\sum_g\mu_g=1$ and $\sum_g\mu_gg=u_\theta$. For $n\ge3$ and $\theta\in[0,\pi]$, with $\theta_A=2\arctan\frac{k}{9k-4}$ and $\theta_E=2\arctan\frac{4k}{k-1}$,
\[
\sqrt{\xi(C^{n-1}P(\theta))}=\begin{cases}
\sqrt2\,\bigl(|u_\theta-1|+|u_\theta-\tfrac{1+i}2|\bigr), & 0\le\theta\le\theta_A,\\[2pt]
\tfrac{4}{\sqrt{10}}\,\bigl|u_\theta-\tfrac{1-i}4\bigr|, & \theta_A\le\theta\le\theta_E,\\[2pt]
\tfrac13\bigl(|1+2u_\theta|+2|1-u_\theta|\bigr), & \theta_E\le\theta\le\pi .
\end{cases}
\]
For $n=2$ ($k=1$, so $\theta_A=2\arctan\frac15$) the first two formulas hold on $[0,\theta_A]$ and $[\theta_A,\pi-\theta_A]$, and $\sqrt{\xi(CP(\theta))}=\sqrt2\bigl(|u_\theta+\frac12|+|u_\theta-\frac i2|\bigr)$ on $[\pi-\theta_A,\pi]$. For every $n\ge2$, in the middle regime $\xi(C^{n-1}P(\theta))=\bigl[(4k-1)^2+(k-1)^2+k^2+2(4k-1)(k\sin\theta-(k-1)\cos\theta)\bigr]/(10k^2)$. The value is even and $2\pi$-periodic in $\theta$.
\end{theorem}

\begin{corollary}\label{cor:C}
\begin{enumerate}[(a)]
\item For every $n\ge2$ the map $\theta\mapsto\xi(C^{n-1}P(\theta))$ on $[0,\pi]$ has a unique maximizer, $\theta_{\max}(2)=\pi/2$ and $\theta_{\max}(n)=\pi-\arctan\frac{k}{k-1}$ for $n\ge3$, and the maximum is $\xi_{\max}(n)=\bigl(4k-1+\sqrt{2k^2-2k+1}\bigr)^2/(10k^2)$. Both increase strictly with $n$; $\lim_{n\to\infty}\theta_{\max}(n)=3\pi/4$ and $\lim_{n\to\infty}\xi_{\max}(n)=(9+4\sqrt2)/5$, every finite value lying below its limit.
\item For every fixed $\theta$ the limit $\lim_{n\to\infty}\xi(C^{n-1}P(\theta))$ exists; as a function of $\theta\in[0,\pi]$ it has a unique maximum, at $3\pi/4$, and it is strictly decreasing on $[2\arctan4,\pi]$, with value $25/9$ at $\pi$. So $\theta=\pi$ is a strict local minimum of the limit as a function of $\theta\in\R/2\pi\Z$.
\item For every $n\ge2$, $\xi(C^{n-1}S)=(13k^2-6k+1)/(5k^2)$, which increases strictly to $13/5$, and $\xi(C^{n-1}Z)>\xi(C^{n-1}S)$ holds exactly for $n\ge5$.
\end{enumerate}
\end{corollary}

Camillo et al.\ computed these quantities numerically for $n\le6$ and wrote: ``We conjecture that, in the limit $n\to\infty$, the local minimum disappears and the curve has a single maximum at $\theta_{\max}=\pi$'' \cite[Sect.~IV.B]{CPHB}. Parts (a) and (b) disprove this in both readings: the maximizers do not move to $\pi$, and the limit curve keeps a local minimum at $\pi$. Part (c) proves for every $n$ their observation that $\xi(C^{n-1}Z)<\xi(C^{n-1}S)$ for $2\le n\le4$ and the reverse for $n\ge5$ \cite[Sect.~IV.B]{CPHB}.

\paragraph{The state.} For states, the stabilizer extent $\xi(\lvert\psi\rangle)$ is the least squared $\ell_1$-norm of a decomposition into stabilizer states \cite[Def.~3]{BBC19}.

\begin{theorem}\label{thm:D}
Let $\lvert C^{n-1}Z\rangle=C^{n-1}Z\lvert+\rangle^{\otimes n}$. For every $n\ge4$, $\xi(\lvert C^{n-1}Z\rangle)=(1+2^{1-n/2})^2$. It decreases strictly to $1$; it equals $\xi(C^{n-1}Z)=9/4$ at $n=4$ and is strictly below $\xi(C^{n-1}Z)$ for every $n\ge5$.
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rlllll}
\toprule
$n$ & $\xi(C^{n-1}Z)$ & $\xi(C^{n-1}S)$ & $\theta_{\max}(n)/\pi$ & $\xi_{\max}(n)$ & $\xi(\lvert C^{n-1}Z\rangle)$\\
\midrule
2 & $1$ & $8/5$ & $0.5$ & $1.6$ & $1$\\
3 & $16/9=1.777778$ & $41/20$ & $0.647584$ & $2.132624$ & $16/9$\\
4 & $9/4$ & $37/16=2.3125$ & $0.704833$ & $5/2$ & $9/4$\\
5 & $361/144=2.506944$ & $157/64=2.453125$ & $0.728811$ & $2.707920$ & $1.832107$\\
6 & $169/64=2.640625$ & $3233/1280=2.525781$ & $0.739735$ & $2.817733$ & $25/16$\\
7 & $6241/2304=2.708767$ & $13121/5120=2.562695$ & $0.744948$ & $2.874077$ & $1.384803$\\
8 & $2809/1024=2.743164$ & $10573/4096=2.581299$ & $0.747494$ & $2.902606$ & $81/64$\\
$\infty$ & $25/9=2.777778$ & $13/5$ & $0.75$ & $2.931371$ & $1$\\
\bottomrule
\end{tabular}
\caption{Values from Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:D} and Corollary~\ref{cor:C} (decimals rounded to six places; the last row lists limits). In the last column the entries for $n=2,3$ are not from Theorem~\ref{thm:D}: $\lvert CZ\rangle$ is a stabilizer state, and $\xi(\lvert CCZ\rangle)=\xi(CCZ)=16/9$ is \cite[Eq.~(31)]{BBC19}, which states both values. The numerical values of \cite[Table~I]{CPHB} ($n\le7$ in the first column, $n\le6$ in the next three) agree with these to the printed digits, except the last digit of the maxima at $n=3$ and $n=6$, which \cite{CPHB} obtained by interpolation.}
\label{tab:values}
\end{table}

\paragraph{Credit.} The extent of unitaries and the value $\xi(CCZ)=16/9$ are due to Bravyi et al.\ \cite[Def.~6, Eq.~(31)]{BBC19}; at $n=3$ our decomposition is their eight-term decomposition of $CCZ$ (Remark~\ref{rem:ccz}), and our Gauss sums are their exponential sums \cite[Lemma~4]{BBC19}. Camillo et al.\ proved that the extent of a diagonal unitary is attained over diagonal Clifford unitaries \cite[Thm.~1]{CPHB} and computed $\xi(C^{n-1}Z)$ for $n\le7$ and the phase-gate values of Table~\ref{tab:values} for $n\le6$ numerically \cite[Table~I]{CPHB}; the averaging step in the proof of Theorem~\ref{thm:B} is a case of their weak symmetry reduction \cite[Lemma~2]{CPHB}. Beverland et al.\ computed the state values $9/4$ and $9/8+1/\sqrt2$ at $n=4,5$ numerically \cite[Table~4]{BCHK}. Dutt et al.\ give the two-term decomposition behind the upper bound of Theorem~\ref{thm:D}, and a witness $\Pi_S-cI$, $S\subseteq\F_2^n$, shaped like our dual vector \cite[App.~B]{DJJMP}. Other magic measures of $C^{n-1}Z$ were bounded by Wei and Liu \cite[App.~D]{WL24} and, for the state, computed by Chen, Yan and Zhou \cite[Prop.~6]{CYZ24}.

To our knowledge, the closed forms of Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:D} for general $n$ are new.

\section{Diagonal Clifford phases and their sums}\label{sec:prelim}

For $f:\F_2^n\to\C$ let $D_f=\sum_xf(x)\lvert x\rangle\langle x\rvert$. Bits $x_j\in\F_2$ are read as integers $0,1$ where an integer is needed. Let
\[
\Dn=\bigl\{\,\omega\,i^{\,b\cdot x}(-1)^{q(x)}\ :\ |\omega|=1,\ b\in\{0,1,2,3\}^n,\ q\in\F_2[x_1,\dots,x_n],\ \deg q\le2\,\bigr\},
\]
where $b\cdot x=\sum_jb_jx_j\in\Z$. We call the elements of $\Dn$ \emph{diagonal Clifford phases}. The diagonal Clifford group is generated by the phase gate $S$ and $CZ$ \cite[Sect.~II.B]{CPHB}; since $D_{i^{x_j}}=S_j$, $D_{(-1)^{x_jx_l}}=CZ_{jl}$ and $(-1)^{x_j}=i^{2x_j}$, the diagonals of the diagonal Clifford unitaries are exactly the elements of $\Dn$ (up to the global phases, which $\omega$ covers). For $f:\F_2^n\to\C$ let
\[
\nrm f=\min\Bigl\{\sum_j|c_j|:\ f=\sum_jc_j\psi_j,\ c_j\in\C,\ \psi_j\in\Dn\Bigr\},
\]
a norm on $\C^{\F_2^n}$ (the minimum exists: up to unit scalars $\Dn$ is finite, and the characters $(-1)^{a\cdot x}\in\Dn$ span). We call $\sum_j|c_j|$ the \emph{weight} of the decomposition $f=\sum_jc_j\psi_j$.

\begin{lemma}\label{lem:dp}
For every $f:\F_2^n\to\C$ with $|f|\equiv1$, $\xi(D_f)=\nrm f^2$.
\end{lemma}

\begin{proof}
By \cite[Thm.~1]{CPHB} with the diagonal Pauli group $\mathcal Z_n$ (generated by the $Z_j$ and $\pm1$, $\pm i$) acting by conjugation \cite[Sect.~II.B]{CPHB}, the extent of a diagonal unitary equals the least squared $\ell_1$-norm over decompositions into diagonal Clifford unitaries. Complex coefficients absorb unit scalars, so this is $\nrm f^2$.
\end{proof}

We pair functions bilinearly, $\langle w,f\rangle=\sum_xw(x)f(x)$. Norm duality in finite dimension gives
\begin{equation}\label{eq:duality}
\nrm f=\max\bigl\{\mathrm{Re}\,\langle w,f\rangle:\ |\langle w,\psi\rangle|\le1\text{ for every }\psi\in\Dn\bigr\};
\end{equation}
we use only the easy inequality $\nrm f\ge\mathrm{Re}\,\langle w,f\rangle$ for every feasible $w$, which follows from $\mathrm{Re}\langle w,\sum c_j\psi_j\rangle\le\sum|c_j|$.

\begin{lemma}[affine maps]\label{lem:affine}
If $\psi\in\mathcal D_m$ and $h:\F_2^e\to\F_2^m$ is an affine map, then $\psi\circ h\in\mathcal D_e$. In particular, every stabilizer state on $m$ qubits is, up to a global phase, $2^{-r/2}\sum_{x\in B}\phi(x)\lvert x\rangle$ for an affine subspace $B\subseteq\F_2^m$ of dimension $r$ and a function $\phi$ that, read in affine coordinates $y\in\F_2^r$ on $B$, lies in $\mathcal D_r$ (that is, $\phi\circ\beta\in\mathcal D_r$ for an affine bijection $\beta\colon\F_2^r\to B$).
\end{lemma}

\begin{proof}
$q\circ h$ has degree at most $2$. Each coordinate of $h$ is an affine form $c_0+\sum_{j\in J}x_j$ over $\F_2$; with $m'=c_0+\sum_{j\in J}x_j$ computed in $\Z$, its $0/1$ value is $m'-2\lfloor m'/2\rfloor$, and $\lfloor m'/2\rfloor\equiv\binom{m'}2\pmod2$ (check $m'\bmod4$). Since $i^{-2t}=(-1)^t$, $i^{(h(x))_l}=i^{m'}(-1)^{\binom{m'}2}$, where $i^{m'}=i^{c_0}\prod_{j\in J}i^{x_j}$ and $\binom{m'}2\bmod2$ is a polynomial of degree at most $2$ in $x$ over $\F_2$. Hence $i^{b\cdot h(x)}\in\mathcal D_e$, and $\mathcal D_e$ is closed under products. For the second claim, by \cite[Thm.~5]{DD03} a stabilizer state has this form with $\phi(y)=(-i)^{\ell(y)}(-1)^{q(y)}$ for a linear form $\ell$ (read as $0/1$) and a polynomial $q$ of degree at most $2$; since $(-i)^{\ell(y)}=i^{3\ell(y)}$ and $i^{3x_1}\in\mathcal D_1$, the first claim gives $\phi\in\mathcal D_r$.
\end{proof}

For $\psi\in\Dn$ let $G(\psi)=\sum_x\psi(x)$. Up to a unit factor, $G(\psi)$ is an exponential sum $\sum_xi^{xBx^{T}}$ with $B$ a symmetric integer matrix, of the kind evaluated in \cite[Lemma~4]{BBC19}; we prove the two facts we need.

\begin{lemma}[Gauss sums]\label{lem:coh}
Let $n\ge1$ and $\psi\in\Dn$. There is a linear subspace $R\le\F_2^n$ such that $|G(\psi)|^2\in\{0,\ 2^n|R|\}$, and if $|G(\psi)|^2=2^n|R|$ then $\psi(x+h)=\psi(x)$ for all $x\in\F_2^n$ and $h\in R$. In particular:
\begin{enumerate}[(a)]
\item $|G(\psi)|=2^n$ only if $\psi$ is constant;
\item $|G(\psi)|^2=2^{2n-1}$ only if $\psi=\omega\,i^{\pm\ell(x)}$ for a unit $\omega$ and a nonzero linear form $\ell$ (read as $0/1$);
\item $|G(\psi)|^2=2^{2n-2}$ only if $\psi$ is constant on each of the four cosets of a subspace of codimension $2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\psi=\omega i^{b\cdot x}(-1)^{q(x)}$ and $\Delta_h(x)=\psi(x+h)\overline{\psi(x)}$. Over $\Z$, $(x+h)_l=x_l+h_l-2x_lh_l$, so $i^{b\cdot(x+h)-b\cdot x}=i^{b\cdot h}(-1)^{\sum_lb_lh_lx_l}$; and $q(x+h)+q(x)$ is affine in $x$ with linear part $\sum_{l<m}c_{lm}(x_lh_m+h_lx_m)$, where $c_{lm}$ are the quadratic coefficients of $q$. Hence $\Delta_h(x)=\kappa_h(-1)^{L_h(x)}$ with $|\kappa_h|=1$ and $L_h$ a linear form depending linearly on $h$. Let $R=\{h:L_h=0\}$, a subspace. Then
\[
|G(\psi)|^2=\sum_{x,y}\psi(y)\overline{\psi(x)}=\sum_h\sum_x\Delta_h(x)=2^n\sum_{h\in R}\kappa_h ,
\]
since $\sum_x(-1)^{L_h(x)}=0$ for $h\notin R$. For $h,h'\in R$, $\kappa_{h+h'}=\Delta_{h'}(x+h)\Delta_h(x)=\kappa_{h'}\kappa_h$, so $\kappa$ is a character of $R$ and $\sum_{h\in R}\kappa_h\in\{0,|R|\}$, with $|R|$ exactly when $\kappa\equiv1$, i.e.\ $\psi(x+h)=\psi(x)$ for $h\in R$. In (a) $R=\F_2^n$. In (b) $R$ is a hyperplane $\ker\ell$, $\psi$ takes a unit value $u$ on $R$ and $v$ on its complement, and $|u+v|^2/4=1/2$ forces $v/u=\pm i$. (c) is the case $|R|=2^{n-2}$.
\end{proof}

Let $\Hx=\mathrm{conv}\,T$, the hexagon with vertices $1,\frac{1+i}2,\frac i2,-\frac12,-\frac i2,\frac{1-i}2$ (the point $\frac12$ is inside).

\begin{lemma}[normalized means]\label{lem:mean}
Let $n\ge1$, $a\in\F_2^n$ and $\psi\in\Dn$ with $\psi(a)=1$, and put $g=2^{-n}G(\psi)$. Then $g\in\Hx$; more precisely $g=1$, or $g\in\{\frac{1\pm i}2\}$, or $g\in\{\pm\frac12,\pm\frac i2\}$, or $|g|^2=1/8$ and $g\in\{\frac{\pm1\pm i}4\}$, or $|g|\le\frac14$. For $n\ge2$ every point of $T$ occurs as $g$ for some such $\psi$.
\end{lemma}

\begin{proof}
Since $\psi(a)=1$, $\omega\in\{\pm1,\pm i\}$ and all values of $\psi$ lie in $\{\pm1,\pm i\}$, so $G(\psi)\in\Z[i]$. By Lemma~\ref{lem:coh}, $G=0$ or $|G|^2=2^{2n-d}$ with $d=n-\dim R$. If $d=0$, $\psi\equiv1$ and $g=1$. If $d=1$, by Lemma~\ref{lem:coh}(b) $\psi$ is $1$ on the half containing $a$ and $\pm i$ on the other, so $g=\frac{1\pm i}2$. If $d\ge2$: $\Z[i]$ is a unique factorization domain in which $1+i$ is the prime of norm $2$, so an element of norm $2^{m}$ is a unit times $(1+i)^m$; with $m=2n-d$ this gives $g\in\{\pm\frac12,\pm\frac i2\}$ for $d=2$ and $g\in\{\frac{\pm1\pm i}4\}$ for $d=3$; and $|g|=2^{-d/2}\le\frac14$ for $d\ge4$. The points $\frac{\pm1\pm i}4$ lie in $\Hx$ (two are midpoints of the edges at $-\frac12$, two lie on the segments from $0$ to $\frac{1\pm i}2$), and the disk $|g|\le\frac14$ lies in $\Hx$, whose edges are at distances $\frac1{\sqrt2},\frac12,\frac1{2\sqrt2},\frac1{2\sqrt2},\frac12,\frac1{\sqrt2}$ from $0$. For the last claim move $a$ to $0$ (Lemma~\ref{lem:affine}); then $1$, $i^{x_1}$, $i^{-x_1}$, $(-1)^{x_1x_2}$, $(-1)^{x_1x_2+x_1+x_2}$, $i^{x_1+x_2}$, $i^{-(x_1+x_2)}$ give $g=1,\frac{1+i}2,\frac{1-i}2,\frac12,-\frac12,\frac i2,-\frac i2$.
\end{proof}

\section{The multi-controlled \texorpdfstring{$Z$}{Z} gate}\label{sec:cnz}

Fix $n\ge2$, $p=1^n$, $k=2^{n-2}$, and $f=(-1)^{x_1x_2\cdots x_n}=1-2\delta_p$, the diagonal of $C^{n-1}Z$. Let $\cV$ be the set of $(n-2)$-dimensional linear subspaces of $\F_2^n$ and, for $V\in\cV$, $g_V=1-2\cdot\mathbf 1_{p+V}$.

\begin{proposition}[dual certificate]\label{prop:lb}
Let $w=(1-k\,\delta_p)/(3k)$. Then $|\langle w,\psi\rangle|\le1$ for every $\psi\in\Dn$, with equality exactly when $\psi=u\cdot1$ or $\psi=u\cdot g_V$ for a unit $u$ and some $V\in\cV$; moreover $\langle w,1\rangle=\langle w,g_V\rangle=1$ and $\langle w,f\rangle=(5k-2)/(3k)$. Hence $\nrm f\ge(5k-2)/(3k)$.
\end{proposition}

\begin{proof}
Both sides scale by $|u|=1$ when $\psi$ is multiplied by a unit, so let $\psi(p)=1$ and $g=2^{-n}G(\psi)$. Then $\langle w,\psi\rangle=(4kg-k)/(3k)=\frac43\bigl(g-\frac14\bigr)$. By Lemma~\ref{lem:mean}, $g\in\Hx$. The vertices of $\Hx$ have distance $\frac34$ ($1$ and $-\frac12$) or $\frac{\sqrt5}4$ (the other four) from $\frac14$, so $\Hx$ lies in the closed disk of radius $\frac34$ about $\frac14$ and meets its boundary only at $1$ and $-\frac12$. Hence $|\langle w,\psi\rangle|\le1$, with equality iff $g\in\{1,-\frac12\}$. If $g=1$ then $\psi\equiv1$ (Lemma~\ref{lem:coh}(a)). If $g=-\frac12$ then $|G|^2=2^{2n-2}$, and by Lemma~\ref{lem:coh}(c) $\psi$ is constant on the four cosets of some $V\in\cV$, with values $u_1=\psi(p)=1$ on $p+V$ and $u_2,u_3,u_4\in\{\pm1,\pm i\}$ on the others; $G=k(u_1+u_2+u_3+u_4)=-2k$ forces $u_2+u_3+u_4=-3$, so $u_2=u_3=u_4=-1$ and $\psi=-g_V$. Conversely $\langle w,1\rangle=\frac43\cdot\frac34=1$, and $-g_V$ has $g=-\frac12$, so $\langle w,g_V\rangle=-\frac43(-\frac34)=1$. Finally $-f$ has value $1$ at $p$ and $2^{-n}G(-f)=-(4k-2)/(4k)$, so $\langle w,f\rangle=-\frac43\bigl(-\frac{4k-2}{4k}-\frac14\bigr)=\frac{5k-2}{3k}$.
\end{proof}

\begin{proposition}[primal certificate]\label{prop:ub}
Let $N=|\cV|=(2^n-1)(2^{n-1}-1)/3$ and $M=(2^{n-1}-1)(2^{n-2}-1)/3$. Then
\[
f=\frac{M}{N-M}\cdot1+\frac1{N-M}\sum_{V\in\cV}g_V ,
\]
each $g_V$ is the diagonal of a real diagonal Clifford unitary, and the weight is $\frac{N+M}{N-M}=\frac{5k-2}{3k}$. More generally, if $\cV'$ is a nonempty multiset of $N'$ elements of $\cV$ such that every nonzero vector lies in exactly $M'$ of them, then $f=\frac{M'}{N'-M'}+\frac1{N'-M'}\sum_{V\in\cV'}g_V$ with the same weight $\frac{5k-2}{3k}$.
\end{proposition}

\begin{proof}
For $V\in\cV$ choose linear forms $\lambda_1,\lambda_2$ with $V=\ker\lambda_1\cap\ker\lambda_2$; then $q_V(x)=(1+\lambda_1(x+p))(1+\lambda_2(x+p))$ has degree at most $2$ and equals $1$ exactly on $p+V$, so $g_V=(-1)^{q_V}\in\Dn$ is real (a product of $CZ$ and $Z$ gates up to a sign). A nonzero $h$ lies in exactly $M'$ members of $\cV'$; $p$ lies in $p+V$ for all of them. So $\sum_{V\in\cV'}g_V(x)$ equals $N'-2N'=-N'$ at $x=p$ and $N'-2M'$ at $x\ne p$. With $\alpha=M'/(N'-M')$ and $\beta=1/(N'-M')$, $\alpha+\beta(N'-2M')=1$ and $\alpha-\beta N'=-1$, so $\alpha+\beta\sum g_V=f$, with weight $\alpha+N'\beta=(N'+M')/(N'-M')$. Counting pairs ($h\ne0$, $V\ni h$) gives $N'(2^{n-2}-1)=M'(2^n-1)$, so $M'/N'=(k-1)/(4k-1)$ and $(N'+M')/(N'-M')=(5k-2)/(3k)$. For $\cV'=\cV$: $V\mapsto V^\perp$ is a bijection from $\cV$ onto the $2$-dimensional subspaces of $\F_2^n$, and counting their ordered bases, six for each, gives $N'=(2^n-1)(2^n-2)/6=N$; $V$ contains a nonzero $h$ iff $V^\perp$ lies in the hyperplane $h^\perp$, so likewise $M'=(2^{n-1}-1)(2^{n-1}-2)/6=M$ (which is $0$ for $n=2$).
\end{proof}

\begin{remark}[Singer orbits]\label{rem:singer}
Identify $\F_2^n$ with the field $\F_{2^n}$ and let $\sigma$ be multiplication by a primitive element; $\sigma$ has order $2^n-1$ and acts regularly on the nonzero vectors. For any $V\in\cV$, the multiset $\{\sigma^jV:0\le j<2^n-1\}$ covers each nonzero $h$ exactly $\#\{j:\sigma^{-j}h\in V\}=|V\setminus0|=2^{n-2}-1$ times. So Proposition~\ref{prop:ub} with $N'=2^n-1=4k-1$ and $M'=k-1$ gives an optimal decomposition with coefficients $\frac{k-1}{3k}$ on $1$ and $\frac1{3k}$ on each $g_{\sigma^jV}$, and at most $2^n-1$ distinct non-constant terms.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:A}, value and decomposition]
By Lemma~\ref{lem:dp} and Propositions~\ref{prop:lb} and~\ref{prop:ub}, $\xi(C^{n-1}Z)=\nrm f^2=((5k-2)/(3k))^2$, and applying $f\mapsto D_f$ to the identity of Proposition~\ref{prop:ub} gives the stated decomposition (Remark~\ref{rem:singer} for the Singer orbit). The value $\frac53-\frac{2^{3-n}}3$ increases strictly with limit $\frac53$. The last sentence of Theorem~\ref{thm:A} is Proposition~\ref{prop:optimal}(b).
\end{proof}

\begin{proposition}[all optimal decompositions]\label{prop:optimal}
\begin{enumerate}[(a)]
\item Let $f=\sum_jc_j\psi_j$, where $\psi_j\in\Dn$ for every $j$ and the weight $\sum_j|c_j|$ equals $\nrm f$. After replacing each $c_j\psi_j$ by $(c_ju_j)(\overline{u_j}\psi_j)$ for suitable units $u_j$, every $\psi_j$ with $c_j\neq0$ is $1$ or some $g_V$ and every nonzero $c_j$ is positive. Conversely, every way of writing $f$ as a nonnegative combination of $1$ and the $g_V$ is optimal.
\item Let $C^{n-1}Z=\sum_jc_jC_j$ with Clifford unitaries $C_j$ and $(\sum_j|c_j|)^2=\xi(C^{n-1}Z)$. Then every $C_j$ with $c_j\ne0$ is diagonal, so (a) applies to the diagonals of the $C_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) With $w$ from Proposition~\ref{prop:lb}, $\sum_j|c_j|=\nrm f=\langle w,f\rangle=\sum_jc_j\langle w,\psi_j\rangle\le\sum_j|c_j|$, so for each $j$ with $c_j\ne0$, $|\langle w,\psi_j\rangle|=1$ and $c_j\langle w,\psi_j\rangle=|c_j|$. By Proposition~\ref{prop:lb}, $\psi_j=u_j\phi_j$ with $\phi_j\in\{1\}\cup\{g_V\}$ and $\langle w,\phi_j\rangle=1$, so $c_ju_j=|c_j|>0$. Conversely, if $f=\alpha\cdot1+\sum_V\beta_Vg_V$ with nonnegative coefficients, its weight is $\alpha+\sum\beta_V=\langle w,f\rangle=\nrm f$.

(b) First, for every Clifford unitary $C$ with diagonal $d(x)=\langle x|C|x\rangle$ we show $|\langle w,d\rangle|\le1$, with equality only if $C$ is diagonal. The vector $\sum_{x,y}\langle x|C|y\rangle\lvert x\rangle\lvert y\rangle=(C\otimes I)\sum_y\lvert y\rangle\lvert y\rangle$ is $2^{n/2}$ times a stabilizer state on $2n$ qubits, since $2^{-n/2}\sum_y\lvert y\rangle\lvert y\rangle$ is a product of $n$ Bell states, hence a stabilizer state, and the Clifford unitary $C\otimes I$ maps stabilizer states to stabilizer states. By Lemma~\ref{lem:affine} there are an affine subspace $B\subseteq\F_2^{2n}$ of dimension $r$, a constant $\gamma>0$ and a function $\phi$ on $B$ with $|\phi|=1$ such that $\langle x|C|y\rangle=\gamma\phi(x,y)$ for $(x,y)\in B$ and $0$ otherwise, and $\phi$, read in affine coordinates $z\in\F_2^r$ on $B$, lies in $\mathcal D_r$. So $d$ vanishes outside $A=\{x:(x,x)\in B\}$ (an affine subspace, possibly empty), $|d|=\gamma$ on $A$, and $\gamma\le1$, as the entries of a unitary have modulus at most $1$. If $A=\F_2^n$, then $x\mapsto(x,x)$ followed by the affine coordinates of $B$ is an affine map $\F_2^n\to\F_2^r$, so $d=\gamma\psi$ with $\psi\in\Dn$ by Lemma~\ref{lem:affine}, and $|\langle w,d\rangle|\le\gamma$ by Proposition~\ref{prop:lb}; if $\gamma=1$, then $|\langle x|C|x\rangle|=1$ for every $x$, so $C\lvert x\rangle=d(x)\lvert x\rangle$ and $C$ is diagonal. If $A\neq\F_2^n$, then $|A|\le2^{n-1}=2k$ and $3k\langle w,d\rangle=\sum_xd(x)-k\,d(p)$; if $p\in A$ this is $\sum_{x\in A\setminus\{p\}}d(x)+(1-k)d(p)$, of modulus at most $(2k-1)+(k-1)=3k-2$, and if $p\notin A$ its modulus is at most $2k$. In both cases $|\langle w,d\rangle|<1$.

Now let $d_j$ be the diagonal of $C_j$, so $f=\sum_jc_jd_j$. By Theorem~\ref{thm:A} and Proposition~\ref{prop:lb}, $\sum_j|c_j|=\frac{5k-2}{3k}=\langle w,f\rangle=\sum_jc_j\langle w,d_j\rangle\le\sum_j|c_j|\,|\langle w,d_j\rangle|\le\sum_j|c_j|$. Hence $|\langle w,d_j\rangle|=1$ whenever $c_j\ne0$, and then $C_j$ is diagonal, $d_j\in\Dn$ and $\sum_j|c_j|=\nrm f$, so (a) applies.
\end{proof}

\begin{remark}[$n=3$]\label{rem:ccz}
For $n=3$, $\cV$ consists of the seven lines $\{0,h\}$, $N=7$, $M=1$, and Proposition~\ref{prop:ub} reads $CCZ=\frac16\bigl(I+\sum_{h\ne0}D_{g_{\{0,h\}}}\bigr)$. The seven $D_{g_{\{0,h\}}}$ are $CZ_{12}$, $CZ_{13}$, $CZ_{23}$, $CZ_{12}CZ_{13}Z_1$, $CZ_{12}CZ_{23}Z_2$, $CZ_{13}CZ_{23}Z_3$ and $-CZ_{12}CZ_{13}CZ_{23}Z_1Z_2Z_3$, the seven non-identity terms of \cite[Eq.~(30)]{BBC19}. Evaluating at $\lvert000\rangle$ shows that a common prefactor of these eight terms must be $\frac16$ (the prefactor printed in \cite[Eqs.~(29), (30)]{BBC19} is $\frac29$, with which the right side of their Eq.~(30) takes the value $\frac43$ at $\lvert000\rangle$), and $(8\cdot\frac16)^2=16/9$ is \cite[Eq.~(31)]{BBC19}.
\end{remark}

\section{Every multi-controlled phase gate}\label{sec:phase}

Let $f_\theta=1+(e^{i\theta}-1)\delta_p$, the diagonal of $C^{n-1}P(\theta)$, with $\varepsilon=2^{-n}$ and $u_\theta=\varepsilon+(1-\varepsilon)e^{i\theta}$ as in Section~1, and for $u\in\C$
\[
\begin{aligned}
\mathcal N(u)&=\min\Bigl\{\sum_{g\in T}|\mu_g|:\ \sum_g\mu_g=1,\ \sum_g\mu_gg=u\Bigr\}\\
&=\max\bigl\{\mathrm{Re}(Au+b):\ A,b\in\C,\ |Ag+b|\le1\text{ for all }g\in T\bigr\}.
\end{aligned}
\]
The two expressions agree by duality for this finite-dimensional problem (the minimum is over a nonempty set, since $T$ affinely spans $\C$, and $A=b=0$ is a strictly feasible point of the maximum); the inequality $\ge$ is $\mathrm{Re}(Au+b)=\mathrm{Re}\sum_g\mu_g(Ag+b)\le\sum|\mu_g|$. Since $|Ag+b|\le1$ is convex in $g$, $T$ may be replaced by $\Hx$ or by any set with convex hull $\Hx$. As $T=\overline T$, $\mathcal N(\bar u)=\mathcal N(u)$.

\begin{proof}[Proof of the first sentence of Theorem~\ref{thm:B}]
We show $\nrm{f_\theta}=\mathcal N(u_\theta)$ for every $n\ge2$ and $\theta\in\R$; Lemma~\ref{lem:dp} then gives $\xi(C^{n-1}P(\theta))=\mathcal N(u_\theta)^2$. Write $\zeta=e^{i\theta}$; note $1-\varepsilon+\varepsilon\zeta=\zeta\,\overline{u_\theta}$. \emph{Lower bound.} Let $(A,b)$ satisfy $|Ag+b|\le1$ on $T$, hence on $\Hx$, and put $w=2^{-n}A\cdot1+b\,\delta_p$. For $\psi\in\Dn$ with $\psi(p)=1$, $\langle w,\psi\rangle=Ag+b$ with $g=2^{-n}G(\psi)\in\Hx$ (Lemma~\ref{lem:mean}), so $w$ is feasible in \eqref{eq:duality}, and $\langle w,f_\theta\rangle=A(1-\varepsilon+\varepsilon\zeta)+b\zeta=\zeta(A\overline{u_\theta}+b)$. Replacing $(A,b)$ by $(\bar\zeta A,\bar\zeta b)$, which is feasible too, gives $\nrm{f_\theta}\ge\mathrm{Re}(A\overline{u_\theta}+b)$, so $\nrm{f_\theta}\ge\mathcal N(\overline{u_\theta})=\mathcal N(u_\theta)$.
\emph{Upper bound.} For each $g\in T$ pick $\psi_g\in\Dn$ with $\psi_g(p)=1$ and $2^{-n}G(\psi_g)=g$ (Lemma~\ref{lem:mean}, $n\ge2$). Let $\mathrm{Aff}_p$ be the group of affine bijections of $\F_2^n$ fixing $p$; it contains $x\mapsto Lx+(L+I)p$ for every $L\in GL(n,2)$, so it is transitive on $\F_2^n\setminus\{p\}$. By Lemma~\ref{lem:affine} the average $\bar\psi_g=|\mathrm{Aff}_p|^{-1}\sum_{h\in\mathrm{Aff}_p}\psi_g\circ h$ has $\nrm{\bar\psi_g}\le1$, and $\bar\psi_g=\delta_p+\frac{2^ng-1}{2^n-1}(1-\delta_p)$. If $\sum_g\mu_g=1$ and $\sum_g\mu_gg=\overline{u_\theta}$, then $\lambda_g=\zeta\mu_g$ satisfies $\sum\lambda_g=\zeta$ and $\sum_g\lambda_g\frac{2^ng-1}{2^n-1}=\frac{2^n\zeta\overline{u_\theta}-\zeta}{2^n-1}=1$, so $f_\theta=\sum_g\lambda_g\bar\psi_g$ and $\nrm{f_\theta}\le\sum|\mu_g|$. Hence $\nrm{f_\theta}\le\mathcal N(\overline{u_\theta})=\mathcal N(u_\theta)$.
\end{proof}

The closed forms in Theorem~\ref{thm:B} and Corollary~\ref{cor:C} follow from Lemmas~\ref{lem:closed} and~\ref{lem:max} on $\mathcal N$ on the circles $|u-\varepsilon|=1-\varepsilon$, which are proved in Appendix~\ref{app:closed} by inversion in circles about suitable centers and stated for every real $\varepsilon\in[0,\frac18]$, since Corollary~\ref{cor:C}(b) uses $\varepsilon=0$. Corollary~\ref{cor:C} is proved there too.

\begin{proof}[Proof of the rest of Theorem~\ref{thm:B}]
Put $\varepsilon=2^{-n}=\frac1{4k}$. For $n\ge3$, $\varepsilon\le\frac18$, and Lemma~\ref{lem:closed} gives the three regimes, with $\frac1{9-16\varepsilon}=\frac k{9k-4}$ and $\frac4{1-4\varepsilon}=\frac{4k}{k-1}$; the case $n=2$ is proved together with Lemma~\ref{lem:closed}. In the middle regime $\xi=\frac85|u_\theta-\frac{1-i}4|^2$, and $4k(u_\theta-\frac{1-i}4)=(1-k)+ik+(4k-1)e^{i\theta}$ gives the stated expression. The value is even and $2\pi$-periodic, as $u_{-\theta}=\overline{u_\theta}$ and $\mathcal N(\bar u)=\mathcal N(u)$.
\end{proof}

\section{\texorpdfstring{The state $C^{n-1}Z\lvert+\rangle^{\otimes n}$}{The multi-controlled Z state}}\label{sec:state}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Write $a=2^{-n/2}$. \emph{Upper bound.} $\lvert C^{n-1}Z\rangle=\lvert+\rangle^{\otimes n}-2a\lvert1^n\rangle$, two stabilizer states (Dutt et al.\ write $(I-2\Pi_S)\lvert+\rangle^{\otimes n}=\lvert+\rangle^{\otimes n}-2a\sum_{x\in S}\lvert x\rangle$ for every $S\subseteq\F_2^n$ \cite[App.~B]{DJJMP}). \emph{Lower bound.} For every vector $\lvert w\rangle$ with $|\langle w|s\rangle|\le1$ for all stabilizer states $\lvert s\rangle$, any decomposition $\sum c_j\lvert s_j\rangle$ has $|\langle w|C^{n-1}Z\rangle|\le\sum|c_j|$ (this is the easy half of \cite[Thm.~4]{BBC19}). Take $\lvert w\rangle=(\lvert+\rangle^{\otimes n}-\lvert1^n\rangle)/(1-a)$. As $\langle+^n|+^n\rangle=1$ and $\langle+^n|1^n\rangle=a$, $\langle w|C^{n-1}Z\rangle=\frac{1-2a^2-a+2a}{1-a}=\frac{(1-a)(1+2a)}{1-a}=1+2a$. It remains to show $|\langle w|s\rangle|\le1$. By Lemma~\ref{lem:affine}, every stabilizer state is, up to a global phase, $\lvert s\rangle=2^{-d/2}\sum_{x\in A}\psi(x)\lvert x\rangle$ with $A$ an affine subspace of dimension $d$ and $\psi\in\mathcal D_d$ in affine coordinates on $A$.
If $1^n\notin A$, then $d\le n-1$ and $|\langle w|s\rangle|=|\langle+^n|s\rangle|/(1-a)\le2^{(d-n)/2}/(1-a)\le2^{-1/2}/(1-a)\le1$, as $a\le\frac14$.
If $1^n\in A$, normalize $\psi(1^n)=1$ and let $g=2^{-d}\sum_A\psi$; then $(1-a)\langle w|s\rangle=2^{(d-n)/2}g-2^{-d/2}$, whose modulus is a convex function of $g$, so it suffices to check the extreme points of the possible $g$: for $d\ge2$ the vertices of $\Hx$ (Lemma~\ref{lem:mean} on $\F_2^d$), for $d=1$ the points $0,1,\frac{1\pm i}2$, for $d=0$ the point $1$. Put $s'=2^{(d-n)/2}/2$ and $r=2^{-d/2}$; for $2\le d\le n$ both lie in $[a,\frac12]$.
$g=1$: $|2^{(d-n)/2}-2^{-d/2}|\le1-a$, both terms lying in $[a,1]$.
$g=-\frac12$: $s'+r$ is convex in $d$, so at most its value at $d=2$ or $d=n$, which is $\frac12+a\le1-a$ for $n\ge4$.
$g=\pm\frac i2$: $s'^2+r^2\le\frac12\le(1-a)^2$.
$g=\frac{1\pm i}2$: $(s'-r)^2+s'^2\le(\frac12-a)^2+\frac14=(1-a)^2-(\frac12-a)\le(1-a)^2$.
$d=1$: $g=0$ gives $2^{-1/2}\le1-a$; $g=\frac{1\pm i}2$ gives squared modulus $a^2-a+\frac12\le(1-a)^2$; $g=1$ is covered above. $d=0$: $|a-1|=1-a$.
So $|\langle w|s\rangle|\le1$ for every stabilizer state, and $\xi\ge(1+2a)^2$.
The value $(1+2a)^2$ decreases strictly in $n$ to $1$. At $n=4$ it is $9/4=\xi(C^3Z)$; at $n=5$ it is $(1+2^{-3/2})^2\approx1.8321$, below $\xi(C^4Z)=361/144\approx2.5069$, and for $n\ge5$ the state value decreases while the gate value increases.
\end{proof}

The hypothesis $n\ge4$ is what the witness needs: at $n=3$ some stabilizer state has $|\langle w|s\rangle|>1$, and the value there is $16/9$ \cite[Eq.~(31)]{BBC19}, not $(1+2^{-1/2})^2$.

\appendix

\section{Proof of the closed form}\label{app:closed}

\emph{Overview.} $\mathcal N(u)$ is the least $\ell_1$-mass of complex weights on $T$ with total $1$ and barycenter $u$. Lemma~\ref{lem:inv} certifies a value of $\mathcal N$ by a circle about a point $z$ that encloses $T$: if the inverse of $u$ in that circle lies in the convex hull of the points of $T$ on it, the lower bound $|u-z|/R$ is attained. Lemma~\ref{lem:edge} is the case of two such points. On the half circle $u_\theta$, $0\le\theta\le\pi$, Lemma~\ref{lem:closed} finds optimal weights supported on $\{1,\frac{1+i}2\}$ for $\theta\le\theta_A$ (the expression $\mathcal N_A$), on the four points of $T$ at distance $\frac{\sqrt{10}}4$ from $z_0=\frac{1-i}4$ for $\theta_A\le\theta\le\theta_E$ ($\mathcal N_V$), and on $\{1,-\frac12\}$ for $\theta\ge\theta_E$ ($\mathcal N_E$); for $\varepsilon=\frac14$ the last regime is replaced by one with weights on $\{-\frac12,\frac i2\}$ ($\mathcal N_L$). Figure~\ref{fig:circles} shows the configuration for $\varepsilon=\frac18$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.2]
\begin{scope}
\clip (-1.0,-1.06) rectangle (1.3,1.12);
\draw[gray!60] (-0.95,0)--(1.25,0);
\draw[gray!60] (0,-1.0)--(0,1.1);
\fill[gray!15] (1,0)--(0.5,0.5)--(0,0.5)--(-0.5,0)--(0,-0.5)--(0.5,-0.5)--cycle;
\draw (1,0)--(0.5,0.5)--(0,0.5)--(-0.5,0)--(0,-0.5)--(0.5,-0.5)--cycle;
\draw[dashed] (0.25,-0.25) circle ({sqrt(10)/4});
\draw[blue] (0.5625,0.0625) circle ({5*sqrt(2)/16});
\draw[red] (0.25,1) circle (1.25);
\draw[very thick] (1,0) arc (0:180:0.875);
\end{scope}
\foreach \q in {(1,0),(0.5,0.5),(0.5,-0.5),(0.5,0),(-0.5,0),(0,0.5),(0,-0.5)} \fill \q circle (0.02);
\fill (0.25,-0.25) circle (0.02) node[below] {$z_0$};
\fill ({0.125+0.875*cos(2*atan(1/7))},{0.875*sin(2*atan(1/7))}) circle (0.025) node[right] {$u_{\theta_A}$};
\fill ({0.125+0.875*cos(2*atan(8))},{0.875*sin(2*atan(8))}) circle (0.025) node[left] {$u_{\theta_E}$};
\node[blue] at (0.97,-0.38) {$\Gamma_A$};
\node[red] at (-0.88,0.85) {$\Gamma_E$};
\node at (1.0,-0.86) {$C_0$};
\node at (1.1,-0.09) {$1$};
\node at (0.5,-0.12) {$\tfrac12$};
\node at (-0.64,-0.14) {$-\tfrac12$};
\end{tikzpicture}
\caption{The hexagon $\Hx$ (shaded) with the seven points of $T$, the point $z_0=\frac{1-i}4$ and the circle $C_0$ about it through $1$ (dashed), the circles $\Gamma_A$ and $\Gamma_E$ of the proof of Lemma~\ref{lem:closed}, and the half circle $u_\theta=\varepsilon+(1-\varepsilon)e^{i\theta}$, $0\le\theta\le\pi$, for $\varepsilon=\frac18$ (thick), with the points $u_{\theta_A}$ and $u_{\theta_E}$ where the regime changes. The circles $\Gamma_{\rm top}$ and $\Gamma_L$ are not drawn.}
\label{fig:circles}
\end{figure}

\begin{lemma}[inversion certificate]\label{lem:inv}
Let $R(z)=\max_{g\in T}|g-z|$. (a) For all $u,z\in\C$, $\mathcal N(u)\ge|u-z|/R(z)$. (b) Let $C$ be the circle with center $z$ and radius $R=R(z)$, $T_C=T\cap C$, $u\neq z$, and $u^*=z+R^2(u-z)/|u-z|^2$ the inverse of $u$ in $C$. If $u^*$ is a convex combination $\sum_{g\in T_C}r_gg$, then $\mathcal N(u)=|u-z|/R$, attained by $\mu_g=r_g(u-z)/(g-z)$ on $T_C$.
\end{lemma}

\begin{proof}
(a) For feasible $\mu$, $u-z=\sum\mu_g(g-z)$, so $|u-z|\le R(z)\sum|\mu_g|$. (b) On $T_C$, $1/(g-z)=\overline{(g-z)}/R^2$, so $\sum\mu_g=(u-z)\overline{(u^*-z)}/R^2=1$; $\sum\mu_g(g-z)=(u-z)\sum r_g$ gives $\sum\mu_gg=u$; and $\sum|\mu_g|=|u-z|/R$. Combine with (a).
\end{proof}

\begin{lemma}[two-point certificate]\label{lem:edge}
Let $g_1\neq g_2$ in $T$, let $u$ be off the line $g_1g_2$, let $K$ be the circle through $g_1,g_2,u$, and let $z$ be the point of $K$ on the perpendicular bisector of $g_1g_2$ on the other side of the line $g_1g_2$ from $u$. If the closed disk with center $z$ through $g_1$ contains $T$, then $\mathcal N(u)=(|u-g_1|+|u-g_2|)/|g_1-g_2|$.
\end{lemma}

\begin{proof}
Let $C$ be the circle with center $z$ through $g_1,g_2$, radius $R$; by hypothesis $R=R(z)$. Inversion in $C$ fixes $g_1,g_2$ and maps $K$, a circle through the center $z$, onto the line $g_1g_2$. $K$ meets $C$ only in $g_1,g_2$; its arc containing $z$ is inside $C$, so the other arc, which contains $u$, is outside $C$ and is the image of the open segment $(g_1,g_2)$ (inside $C$). So $u^*\in[g_1,g_2]$ and Lemma~\ref{lem:inv}(b) applies. Its certificate is supported on $\{g_1,g_2\}$, where $\sum\mu=1$, $\sum\mu g=u$ have the unique solution $\mu_{g_1}=\frac{u-g_2}{g_1-g_2}$, $\mu_{g_2}=\frac{g_1-u}{g_1-g_2}$.
\end{proof}

\begin{lemma}[closed form]\label{lem:closed}
Let $0\le\varepsilon\le\frac18$, $u=\varepsilon+(1-\varepsilon)e^{i\theta}$ with $\theta\in[0,\pi]$, $\theta_A=2\arctan\frac1{9-16\varepsilon}$ and $\theta_E=2\arctan\frac4{1-4\varepsilon}$. Let $\mathcal N_A(u)$, $\mathcal N_V(u)$, $\mathcal N_E(u)$ be the three expressions of Theorem~\ref{thm:B}, in this order, with $u$ in place of $u_\theta$. Then $\mathcal N(u)$ equals $\mathcal N_A(u)$, $\mathcal N_V(u)$, $\mathcal N_E(u)$ for $\theta$ in $[0,\theta_A]$, $[\theta_A,\theta_E]$, $[\theta_E,\pi]$ respectively; at $\theta_A$ and $\theta_E$ the two formulas agree.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:closed}, and of Theorem~\ref{thm:B} for $n=2$]
For $\varepsilon=\frac14$ the same formula gives $\theta_A=2\arctan\frac15$; put $\mathcal N_L(u)=\sqrt2(|u+\frac12|+|u-\frac i2|)$. We also show that for $\varepsilon=\frac14$, $\mathcal N=\mathcal N_A$ on $[0,\theta_A]$, $\mathcal N_V$ on $[\theta_A,\pi-\theta_A]$ and $\mathcal N_L$ on $[\pi-\theta_A,\pi]$, which is Theorem~\ref{thm:B} for $n=2$.
\emph{Middle regime.} Let $z_0=\frac{1-i}4$ and $C_0$ the circle about $z_0$ of radius $\frac{\sqrt{10}}4$. The squared distances from $z_0$ are $\frac{10}{16}$ for $1,\frac{1+i}2,\frac i2,-\frac12$ (the set $T_0$) and $\frac2{16}$ for $\frac12,\frac{1-i}2,-\frac i2$, so $R(z_0)=\frac{\sqrt{10}}4$. $Q=\mathrm{conv}\,T_0$ is bounded by the lines $x+y=1$, $y=\frac12$, $y-x=\frac12$ (on each of which $z_0$ lies on the same side as $Q$) and $y=0$ (on which $z_0$ lies on the other side). Inversion in $C_0$ maps the line through two points of $T_0$ onto the circle through them and $z_0$, and the open half-plane not containing $z_0$ onto the open disk of that circle. So $u^*\in Q$ iff $u$ lies outside the open disks of
\[
\Gamma_A=\bigl(\tfrac{9+i}{16},\tfrac{5\sqrt2}{16}\bigr),\ \ \Gamma_{\rm top}=\bigl(\tfrac14+\tfrac i6,\tfrac5{12}\bigr),\ \ \Gamma_L=\bigl(\tfrac{-1+i}{16},\tfrac{5\sqrt2}{16}\bigr)
\]
and inside the closed disk of $\Gamma_E=(\frac14+i,\frac54)$ (center, radius; each passes through $z_0$ and the two ends of its edge). Expanding $|u-c|^2$ with $u=\varepsilon+(1-\varepsilon)e^{i\theta}$ and dividing by $2(1-\varepsilon)>0$: $u$ is in the closed disk of $\Gamma_E$ iff $(\frac14-\varepsilon)(1-\cos\theta)\le\sin\theta$, i.e.\ iff $\theta\le\theta_E$ (for $\varepsilon=\frac14$, always); and $u$ is outside the open disk of $\Gamma_A$ iff $(9-16\varepsilon)(1-\cos\theta)\ge\sin\theta$, i.e.\ (for $\theta\in(0,\pi]$; at $\theta=0$ both sides vanish) iff $\theta\ge\theta_A$. Further $|u-(\frac14+\frac i6)|\ge(1-\varepsilon)-|\frac14-\varepsilon+\frac i6|\ge\frac34-\frac{\sqrt{13}}{12}>\frac5{12}$ for $\varepsilon\le\frac14$, and $|u-\frac{-1+i}{16}|\ge\frac78-\frac{\sqrt{10}}{16}>\frac{5\sqrt2}{16}$ for $\varepsilon\le\frac18$. So for $\varepsilon\le\frac18$ the point $u$ never lies in the open disks of $\Gamma_{\rm top}$ and $\Gamma_L$, and $u^*\in Q$ iff $\theta=0$ or $\theta_A\le\theta\le\theta_E$. For $\varepsilon=\frac14$ the map $\tau(z)=\frac12-\bar z$ fixes $z_0$, maps $\Hx$ onto itself, $\Gamma_A$ onto $\Gamma_L$ and $u_\theta$ to $u_{\pi-\theta}$, so for $\theta\in[0,\pi)$, $u_\theta$ is outside the open disk of $\Gamma_L$ iff $\pi-\theta\ge\theta_A$. Lemma~\ref{lem:inv}(b) gives $\mathcal N=\mathcal N_V$ in the stated ranges ($u\ne z_0$ as $|u-\varepsilon|=1-\varepsilon>|z_0-\varepsilon|$).

\emph{First regime.} Apply Lemma~\ref{lem:edge} with $g_1=1$, $g_2=\frac{1+i}2$, whose bisector is $z(s)=z_0+s(1+i)$, $s\in\R$. (i) \emph{Admissible centers.} With $r(s)^2=|z(s)-1|^2=2s^2-2s+\frac58$, the squared distances from $z(s)$ to $\frac i2,-\frac12,-\frac i2,\frac{1-i}2,\frac12$ are $2s^2-s+\frac58$, $2s^2+s+\frac58$, $2s^2+s+\frac18$, $2s^2+\frac18$, $2s^2-s+\frac18$, all at most $r(s)^2$ for $s\le0$; so the disk about $z(s)$ through $g_1$ contains $T$ when $s\le0$. (ii) \emph{The center of Lemma~\ref{lem:edge}.} For $\theta\in(0,\theta_A]$ (note $\theta_A<\frac\pi2$), $u=x+iy$ satisfies $x+y>1$, beyond the line $g_1g_2$. The power $P_s=|u-z(s)|^2-r(s)^2$ of $u$ with respect to the circle about $z(s)$ through $g_1$ equals $P_0-2s(x+y-1)$, decreasing in $s$. Let $z(s_K)$ be the center of $K$, so $P_{s_K}=0$; the point of $K$ on the bisector on the far side from $u$ is $z(s_K-r(s_K)/\sqrt2)$ (the point $z(s)$ moves by $\sqrt2$ per unit of $s$), and $s_K-r(s_K)/\sqrt2\le0$ iff $s_K\le\frac5{16}$ (for $s>0$ this is $s^2\le r(s)^2/2$). (iii) \emph{Translation to $\theta$.} The circle about $z(\frac5{16})=\frac{9+i}{16}$ through $g_1$ is $\Gamma_A$, so $s_K\le\frac5{16}$ iff $P_{5/16}\le0$ iff $u$ is in the closed disk of $\Gamma_A$ iff $\theta\le\theta_A$. Lemma~\ref{lem:edge} gives $\mathcal N_A$ ($|g_1-g_2|=\frac1{\sqrt2}$); at $\theta=0$, $\mathcal N(1)=1=\mathcal N_A(1)$.

\emph{Last regime} ($\varepsilon\le\frac18$). Apply Lemma~\ref{lem:edge} with $g_1=1$, $g_2=-\frac12$; the bisector is $z=\frac14+iy$, and the disk about it through $1$ (radius$^2$ $\frac9{16}+y^2$) contains $T$ iff $|y|\le\frac14$, because the squared distances to $\frac{1+i}2,\frac i2$ are $y^2-y+\frac5{16}$, to $\frac{1-i}2,-\frac i2$ are $y^2+y+\frac5{16}$, and to $\frac12$ is $y^2+\frac1{16}$. For $\theta\in[\theta_E,\pi)$, $\mathrm{Im}\,u>0$ and the power of $u$ is $P_y=P_0-2y\,\mathrm{Im}\,u$, decreasing in $y$. If $\frac14+iy_K$ is the center of $K$, its lower bisector point is at height $y_K-\sqrt{9/16+y_K^2}$, which is $\ge-\frac14$ iff $y_K\ge1$, iff $P_1\ge0$, iff $u$ is outside the open disk of $\Gamma_E$, iff $\theta\ge\theta_E$. Lemma~\ref{lem:edge} gives $\mathcal N_E$ ($|g_1-g_2|=\frac32$). At $\theta=\pi$, $u=2\varepsilon-1$ is real and Lemma~\ref{lem:inv}(b) with $z=\frac14$, $R=\frac34$ gives $u^*\in[-\frac12,\frac14)$ and $\mathcal N=\frac43(\frac14-u)=\mathcal N_E(u)$.

\emph{Case $\varepsilon=\frac14$, last regime.} $\mathcal N$ depends on $T$ only through $\Hx$, and $\tau$ preserves $\Hx$ (with $\sum\bar\mu_g\tau(g)=\tau(u)$ when $\sum\mu_g=1$, $\sum\mu_gg=u$), so $\mathcal N(u_\theta)=\mathcal N(\tau(u_\theta))=\mathcal N(u_{\pi-\theta})$, and $\mathcal N_L(u_\theta)=\mathcal N_A(u_{\pi-\theta})$.

Agreement at the boundaries holds because each formula equals $\mathcal N$ on a closed interval and the intervals share their endpoints.
\end{proof}

\begin{lemma}[maximizer]\label{lem:max}
Let $0\le\varepsilon\le\frac18$, $u_\theta=\varepsilon+(1-\varepsilon)e^{i\theta}$, and $\theta_E$ as in Lemma~\ref{lem:closed}. On $[0,\pi]$, $\theta\mapsto\mathcal N(u_\theta)$ has the unique maximizer $\theta^*=\pi-\arctan\frac1{1-4\varepsilon}$, with maximum $\frac4{\sqrt{10}}\bigl(1-\varepsilon+|\varepsilon-\frac{1-i}4|\bigr)$, and it is strictly decreasing on $[\theta_E,\pi]$. As $\varepsilon$ decreases, $\theta^*$ and the maximum increase strictly.
\end{lemma}

\begin{proof}
\emph{Middle regime.} $\mathcal N_V$ is $\frac4{\sqrt{10}}$ times the distance from $z_0$ to the point $u_\theta$ of the circle $|u-\varepsilon|=1-\varepsilon$; it is maximal only at the point in the direction $\varepsilon-z_0=(\varepsilon-\frac14)+\frac i4$, i.e.\ at $\theta^*$, with the stated value. Since $\frac1{1-4\varepsilon}\ge1$, $\frac\pi2<\theta^*\le\frac{3\pi}4$; and $\theta_A<\frac\pi4$ (as $\frac1{9-16\varepsilon}\le\frac17<\tan\frac\pi8$), $\theta_E>\frac{3\pi}4$ (as $\frac4{1-4\varepsilon}\ge4>\tan\frac{3\pi}8$). So $\theta^*$ lies inside the middle regime.
\emph{Last regime.} Here $|1-u|=2(1-\varepsilon)\sin\frac\theta2$ and $|1+2u|^2=9-8(1+2\varepsilon)(1-\varepsilon)\sin^2\frac\theta2$. With $\eta=\sin\frac\theta2$, $\frac{d}{d\theta}\mathcal N_E=\frac23(1-\varepsilon)\cos\frac\theta2\bigl[1-2(1+2\varepsilon)\eta/|1+2u|\bigr]$, which is negative for $\theta<\pi$ when $12(1+2\varepsilon)\eta^2>9$; this holds as $\eta^2\ge\sin^2\frac{\theta_E}2\ge\frac{16}{17}$. So $\mathcal N=\mathcal N_E$ is strictly decreasing on $[\theta_E,\pi]$, and there $\mathcal N\le\mathcal N(u_{\theta_E})<\mathcal N(u_{\theta^*})$.
\emph{First regime.} Adding to an optimal $\mu$ for $u=1$ (namely $\mu=\delta_1$) the weights $\pm\frac23(u-1)$ on $1$ and $-\frac12$ shows $\mathcal N(u)\le1+\frac43|u-1|$. On $[0,\theta_A]$, $|u-1|\le2\sin\frac{\theta_A}2\le\frac2{\sqrt{50}}$, so $\mathcal N^2\le(1+\frac8{3\sqrt{50}})^2<1.897$. At $\theta=\frac\pi2$ (middle regime) $\mathcal N^2=\frac85\bigl((\frac14-\varepsilon)^2+(\frac54-\varepsilon)^2\bigr)\ge\frac{41}{20}$, so the first regime holds no maximizer.
\emph{Monotonicity in $\varepsilon$.} With $t=4\varepsilon$, the maximum is $\bigl(4-t+\sqrt{(1-t)^2+1}\bigr)/\sqrt{10}$, strictly decreasing in $t\in[0,1]$ (its $t$-derivative is $\bigl(-1-(1-t)/\sqrt{(1-t)^2+1}\bigr)/\sqrt{10}<0$), and $\theta^*=\pi-\arctan\frac1{1-t}$ increases strictly as $t$ decreases.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
(a) For $n\ge3$, Lemma~\ref{lem:max} with $\varepsilon=\frac1{4k}\le\frac18$ gives the unique maximizer $\theta^*=\pi-\arctan\frac{k}{k-1}$ and, squared, the maximum $(4k-1+\sqrt{2k^2-2k+1})^2/(10k^2)$; both increase strictly with $n$. For $n=2$ ($\varepsilon=\frac14$, regimes as in the proof of Lemma~\ref{lem:closed}): in the middle regime the maximizer is in the direction $\frac i4$, $\theta=\frac\pi2$, with $\mathcal N^2=\frac85|\frac14+\frac34i-z_0|^2=\frac85$. On $[0,\theta_A]$, $|u-1|=\frac32\sin\frac\theta2$ increases and $|u-\frac{1+i}2|^2=\frac78-\frac38\cos\theta-\frac34\sin\theta$ decreases (its derivative is negative while $\tan\theta<2$); bounding the first by its value at the right end and the second by its value at the left end of each third of $[0,\theta_A]$ gives $\mathcal N_A\le1.1395,\ 1.1782,\ 1.2133$, all below $\sqrt{8/5}\approx1.2649$; the last regime is the mirror image. So $\theta_{\max}(2)=\frac\pi2<\theta_{\max}(3)$, and $\xi_{\max}(2)=\frac85$ is the formula of (a) at $k=1$ ($t=1$ in the proof of Lemma~\ref{lem:max}), so $\xi_{\max}(2)<\xi_{\max}(3)$ by the strict decrease in $t$ shown there. As $n\to\infty$, $\theta_{\max}(n)\to\pi-\arctan1=\frac{3\pi}4$ and $\xi_{\max}(n)\to(4+\sqrt2)^2/10=(9+4\sqrt2)/5$; by the strict increase every finite value lies below its limit.

(b) $\mathcal N$ is a finite convex function on $\C$, hence continuous, and $u_\theta\to e^{i\theta}$ as $n\to\infty$, so the limit is $\mathcal N(e^{i\theta})^2$. By Lemma~\ref{lem:closed} with $\varepsilon=0$ it equals $\mathcal N_E(-1)^2=\frac{25}9$ at $\theta=\pi$, and by Lemma~\ref{lem:max} with $\varepsilon=0$ its unique maximum on $[0,\pi]$ is at $\frac{3\pi}4$ and it is strictly decreasing on $[2\arctan4,\pi]$. It is even in $\theta$ (Theorem~\ref{thm:B}), so $\pi$ is a strict local minimum on the circle.

(c) $\theta=\frac\pi2$ lies in the middle regime for every $n\ge2$ ($\frac k{9k-4}<1<\frac{4k}{k-1}$ for $n\ge3$, and $\frac\pi2\in[\theta_A,\pi-\theta_A]$ for $n=2$). Substituting it in the middle-regime formula of Theorem~\ref{thm:B} gives $\frac{13k^2-6k+1}{5k^2}$, which increases strictly to $\frac{13}5$, as $13-6t+t^2$ decreases on $t=\frac1k\in(0,1]$. The difference with Theorem~\ref{thm:A} is $\frac{5(5k-2)^2-9(13k^2-6k+1)}{45k^2}=\frac{8k^2-46k+11}{45k^2}$; the roots of the numerator are $\frac14$ and $\frac{11}2$, so the difference is negative for $k\in\{1,2,4\}$ ($2\le n\le4$) and positive for every $k\ge8$ ($n\ge5$).
\end{proof}

\section*{AI use}

AI systems are not authors. The author directed the project and is responsible for this note. The results, proofs and text were produced by Anthropic's Claude models working through Claude Code. Claude Opus 5.5 found the theorems and their proofs (the dual vector of Proposition~\ref{prop:lb} from optimal solutions of linear programs for small $n$) and drafted the text. Separate Claude agents re-derived every proof, recomputed the printed values with their own programs and read the note as referees; their corrections were applied. An OpenAI model, run through the Codex command-line tool, read a pre-publication draft; each item it raised was checked against the text, and the confirmed ones were repaired. These agent checks are not peer review.

\end{document}